\documentclass[11pt,letterpaper]{article}
\usepackage[utf8]{inputenc}
\usepackage[T1]{fontenc}
\usepackage{lmodern}
\usepackage[margin=1in]{geometry}
\usepackage{microtype}
\usepackage{amsmath,amssymb,amsthm,mathtools}
\usepackage{enumitem,needspace}
\usepackage[font=small,labelfont=bf]{caption}
\usepackage[dvipsnames]{xcolor}
\usepackage{tikz-cd}
\definecolor{wine}{RGB}{116,36,46}
\definecolor{pine}{RGB}{18,91,65}
\definecolor{ink}{RGB}{21,61,109}
\usepackage[colorlinks=true,linkcolor=wine,citecolor=pine,urlcolor=ink,
 hypertexnames=false,bookmarksnumbered=true,bookmarksopen=true,
 pdftitle={The local-global principle for equivariant epsilon constants at the prime two},
 pdfauthor={Kun He and Wenjie Jian}]{hyperref}
\usepackage[capitalize,nameinlink,noabbrev]{cleveref}
\usepackage{thmtools,thm-restate}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{corollary}[theorem]{Corollary}
\theoremstyle{definition}
\newtheorem{example}[theorem]{Example}
\theoremstyle{remark}

\numberwithin{equation}{section}
\setlist[enumerate]{label=\textup{(\roman*)},ref=\textup{(\roman*)},leftmargin=2.1em,itemsep=.25em}
\allowdisplaybreaks[2]
\newcommand{\Q}{\mathbb Q}
\newcommand{\Z}{\mathbb Z}
\newcommand{\R}{\mathbb R}
\newcommand{\Qb}{\overline{\mathbb Q}_p}
\newcommand{\OO}{\mathcal O}
\newcommand{\K}{\mathcal K_p}
\newcommand{\Rep}{\mathcal R}
\newcommand{\ab}{\mathrm{ab}}
\newcommand{\nr}{\mathrm{nr}}
\newcommand{\loc}{\mathrm{loc}}
\newcommand{\one}{\mathbf 1}
\newcommand{\id}{\mathrm{id}}
\newcommand{\globalclass}[2]{T\Omega^{\loc}(#1/#2,1)}
\DeclareMathOperator{\Gal}{Gal}
\DeclareMathOperator{\Hom}{Hom}
\DeclareMathOperator{\ind}{ind}
\DeclareMathOperator{\res}{res}
\DeclareMathOperator{\quot}{quot}
\DeclareMathOperator{\Ind}{Ind}
\DeclareMathOperator{\Res}{Res}
\DeclareMathOperator{\Irr}{Irr}
\DeclareMathOperator{\Cl}{Cl}
\DeclareMathOperator{\Det}{Det}

\newcommand{\journaldoi}[1]{\href{https://doi.org/#1}{doi:\nolinkurl{#1}}}

\makeatletter
\renewcommand{\@maketitle}{%
  \begin{center}
    {\LARGE\@title\par}
    \vskip 1.2em
    {\large\lineskip .5em\begin{tabular}[t]{c}\@author\end{tabular}\par}
  \end{center}\par}
\makeatother
\title{The local--global principle for equivariant\\epsilon constants at the prime two}
\author{Kun He\thanks{Renmin University of China. \texttt{hekun2023@ruc.edu.cn}.}
\and Wenjie Jian\thanks{Beijing Institute of Technology. \texttt{1120233310@bit.edu.cn}.}}
\date{}

\begin{document}
\maketitle
\begin{abstract}
Breuning proved that the local equivariant epsilon constant conjecture
implies the $p$-component of the global conjecture and established the
converse for odd primes. We prove the converse at two over every finite
extension of $\Q_2$. For any prime $p$, it suffices to test totally real
Galois extensions whose base has a unique place above $p$ and whose group
is a direct product of a $p$-group and a cyclic group of order prime to $p$.
We realize each local extension with such a group as a completion so that
all irreducible characters of the decomposition group extend to the global
group. The construction permits the exceptional doubling in Grunwald--Wang.
The integral group logarithm on the kernel of abelianization gives
injectivity of induction on relative $K$-groups for these realizations.
The known global abelian case over $\Q$ also yields a short proof of local
vanishing for all abelian extensions of $\Q_2$.
Combining the converse with the global comparison in our companion
preprint gives Breuning's local conjecture at every prime.
\end{abstract}

\section{Introduction}\label{sec:intro}

A global formula for epsilon constants can lose local information twice.
Several places can contribute to the same class, and induction from a
decomposition group can kill a nonzero class even when there is only one
contributing place. We show how to choose a global extension in which
both losses are avoided.

Fix a prime $p$ and write $\K(G)=K_0(\Z_p[G],\Q_p[G])$ for a finite
group $G$. Let $L/k$ be a finite Galois extension of number fields with group $G$.
For each $v\mid p$ choose one place $w$ of $L$ over $v$, and identify
$G_w\le G$ with $\Gal(L_w/k_v)$. Breuning's formula is
\begin{equation}\label{eq:sum}
  \globalclass{L}{k}_p=\sum_{v\mid p}\ind_{G_w}^G R_{L_w/k_v}
       \qquad\text{in }\K(G).
\end{equation}
Here the left side is the $p$-component of the global class of Bley and
Burns~\cite{BB03}, in the notation of
Breuning and Burns~\cite[Theorem~5.2 and Remark~5.4]{BB07}.
For a finite Galois extension $M/F$ of $p$-adic fields, $R_{M/F}$ is the local
class of Breuning~\cite{Br04}. It compares Galois Gauss sums with a
cohomological term, an unramified term and an Euler factor correction.
We follow \cite[Conjectures 16 and 18, Theorem~19]{BD} and
\cite[Theorem~5.1 and (5.1)]{JN}.

Call a group \emph{direct $p$-elementary} if it is isomorphic to $P\times C$
with $P$ a finite $p$-group and $C$ cyclic of order prime to $p$. Either
factor may be trivial.

\begin{theorem}\label{thm:main}
For each prime $p$ the following assertions are equivalent.
\begin{enumerate}
\item\label{it:local} For every finite extension $F/\Q_p$ and every finite
Galois extension $M/F$, one has $R_{M/F}=0$.
\item\label{it:global} For every finite Galois extension $L/k$ of number
fields, one has $\globalclass{L}{k}_p=0$.
\item\label{it:test} The equality $\globalclass{L}{k}_p=0$ holds for every
finite Galois extension $L/k$ of totally real number fields for which $k$
has exactly one place above $p$ and $\Gal(L/k)$ is direct $p$-elementary.
\end{enumerate}
\end{theorem}

Breuning's Theorems 4.1 and 4.3, as recorded in
\cite[Theorem~19]{BD} and \cite[p.~2]{Ni}, give \eqref{eq:sum} for every
prime and the implication \ref{it:global}$\Rightarrow$\ref{it:local}
for odd primes. The new direction here is
\ref{it:test}$\Rightarrow$\ref{it:local}, including at two.
The place condition in \ref{it:test} is on $k$. Several places of $L$
may lie above that place. The ground field varies with the local problem.

\subsection{Two obstructions}

Suppose first that $k$ has just one place $v$ above $p$, with $k_v=F$.
One might try to find $L/k$ with completion $M/F$ and global group
$\Gal(M/F)$. Already for $k=\Q$ and $M$ the unramified extension of
$\Q_2$ of degree eight, this is impossible. A faithful local character
$\chi$ takes a uniformizer to a primitive eighth root of unity, up to
inversion. The exceptional element in the Grunwald--Wang theorem is
$16$, and $\chi(16)=-1$. Thus $\chi$ extends to a global character of
order sixteen but cannot extend with order eight
\cite[Appendix~A]{Conrad}. See also \cite[Remark~2]{BD}.
This is an obstruction to prescribing the extension. The local class
in this example vanishes by tame ramification.

Enlarging the group introduces the second difficulty, noted in
\cite[after (5.1)]{JN}. We illustrate it on the relative group itself.

\begin{example}\label{ex:fusion}
Take $p=2$. Embed $A=\langle r\rangle$ of order four into the dihedral group $D$ of
order eight as the rotations. Write $\chi(r)=\iota$ with $\iota^2=-1$.
In the character coordinates $\one,\chi,\chi^2,\chi^3$ the tuple
\[
                         (1,\iota,1,-\iota)
\]
comes from a unit of $\Q_2[A]$ by Galois equivariance. The coefficient of
the identity is $1/2$ by Fourier inversion. Its class in
$\K(A)=\Q_2[A]^\times/\Z_2[A]^\times$ is therefore nonzero.
Its square is represented by $r^2$. In every restricted $D$-representation
the multiplicities of $\chi$ and $\chi^3$ agree, since a reflection inverts
$r$. Thus induction to $\K(D)$ kills the class by the determinant formula
\eqref{eq:operations} below.
\end{example}

\subsection{Keeping all the characters}

Our choice of the larger group is governed by the following criterion.
For any finite group $G$, write $\Rep(G)$ for its group of virtual
characters over $\Qb$.

\begin{theorem}\label{thm:inject}
Let $i:P\hookrightarrow W$ be an inclusion of finite $p$-groups such that
$i^*:\Rep(W)\to\Rep(P)$ is surjective. For every cyclic group $C$ of
order prime to $p$, the map
\[
    (i\times\id_C)_*:\K(P\times C)\longrightarrow\K(W\times C)
\]
induced by extension of scalars is injective.
\end{theorem}

Surjectivity here is integral. It implies two different separation properties.
No two conjugacy classes of $P$ merge in $W$, and $P^{\ab}\to W^{\ab}$
is injective. The first property controls a lattice in the module of
conjugacy classes. The second lets us remove the abelian part of a
determinant before applying the group logarithm. In particular the proof
retains information at roots of unity.

To arrange the hypothesis, we globalize one irreducible representation
of $P$ at a time. Each is induced from a line, and the inducing field can
be built by a tower of cyclic extensions of degree $p$. Only the character
at the top can require the exceptional doubling. At two this still gives
a representation with finite $2$-group image. Taking the joint image of
all the representations gives a single global group in which every
irreducible character of $P$ extends. It is important that a different
tower may be used for each character.

\paragraph{Related work.}
The problem of extending local representations into a given finite group
was considered by Khare and Prasad~\cite[\S3]{KP}. For supersolvable groups, Harpaz and Wittenberg
\cite[Theorem~B and its corollary]{HW} reduce the Grunwald problem to
the Brauer--Manin obstruction. Their corollary on arbitrary local
prescriptions excludes the places above $p$ for a nontrivial $p$-group.
In the arithmetic tensor curve series, OpenAI uses a single completion
and the possible doubling of a finite character in
\cite[Lemmas 64.5--64.6]{ATCB}, and totally real towers of cyclic
extensions in \cite[Lemma~66.4]{ATCT}. We need joint control of the
global image and of the restriction of its characters. We use the
determinant descent of \cite[Theorem~7.7]{ATCA} to pass from elementary
sections to an arbitrary finite group.

There are many direct vanishing results for local classes.
For example, \cite[Theorem~1]{BD} treats small degrees over $\Q_p$,
\cite[Theorem~1]{BC16} treats certain weakly ramified abelian extensions
at odd primes, and \cite[Propositions 5.2--5.3]{JN} exploits the structure
of particular integral group rings. Our result relates the universal
vanishing assertions. It also supplies a way to transfer a putative
counterexample to a single totally real extension.

\section{Reduction to elementary sections}\label{sec:assembly}

We separate the arithmetic of constructing a global extension from the
algebra of detecting the class. We write $\res$ for restriction of scalars
to a subgroup and $\quot$ for the map induced by a quotient of groups.
A \emph{section} of $G$ means a quotient $H/N$ with $N\unlhd H\le G$. We include $N=H$, so the trivial quotient
also occurs.

\begin{proposition}\label{prop:globalize}
Let $k$ be totally real, let $v\mid p$ and put $F=k_v$. Suppose that
$M/F$ is Galois with group $P\times C$ as in \cref{thm:inject}.
There is a totally real finite Galois extension $L/k$ with a place $w\mid v$
such that $L_w=M$ over $F$ and
\[
 \Gal(L/k)=W\times C,\qquad
     \Gal(L_w/F)\hookrightarrow\Gal(L/k)
       \quad\text{is}\quad i\times\id_C
\]
under suitable identifications. Here $W$ is a $p$-group and every
absolutely irreducible representation of $P$ extends to $W$.
\end{proposition}

\begin{proposition}\label{prop:detect}
For any finite group $G$, the map
\[
   \K(G)\ \longrightarrow\
   \prod_{\substack{N\unlhd H\le G\\ H/N\ \text{direct }p\text{-elementary}}}
       \K(H/N),\qquad
   a\ \longmapsto\ \bigl(\quot_{H/N}^H\res_H^G a\bigr)_{H,N}
\]
is injective.
\end{proposition}

The contribution from a section is itself a local class. For
$G=\Gal(M/F)$ and $N\unlhd H\le G$, the formula is
\begin{equation}\label{eq:compat}
    \quot^H_{H/N}\res_H^G R_{M/F}=R_{M^N/M^H}.
\end{equation}
The quotient identity is \cite[Theorem~5.1(i)]{JN}. We verify the
restriction identity in \cref{sec:restriction}. Our argument needs the
equality of classes even when the original class is nonzero.

\begin{proof}[Proof of \cref{thm:main} assuming the stated ingredients]
The implication \ref{it:local}$\Rightarrow$\ref{it:global} follows from
\eqref{eq:sum}, and \ref{it:global} implies \ref{it:test}.
Assume \ref{it:test}. First let $M/F$ have direct $p$-elementary group.
Choose a totally real $k$ having a single place $v$ over $p$ with $k_v=F$,
as in \cref{lem:field} below. Apply \cref{prop:globalize}. Since the sum
in \eqref{eq:sum} has just one term, we obtain
\begin{equation}\label{eq:single}
         0=\globalclass{L}{k}_p=(i\times\id_C)_*R_{M/F}.
\end{equation}
The character restriction is surjective, so \cref{thm:inject} gives
$R_{M/F}=0$.

For a general $M/F$, apply this conclusion to $M^N/M^H$ for every direct
$p$-elementary section of $\Gal(M/F)$. The base $M^H$ is again finite
over $\Q_p$. By \eqref{eq:compat}, every coordinate of $R_{M/F}$ in
\cref{prop:detect} vanishes. This proves \ref{it:local}.
\end{proof}

This proof gives a statement about recovering classes independent of
their definition. For a collection $a_{M/F}\in\K(\Gal(M/F))$ compatible
with isomorphisms and satisfying \eqref{eq:compat} with $a$ in place of
$R$, form the sums on the right of \eqref{eq:sum}.

\begin{corollary}\label{cor:recover}
The family of sums indexed by the extensions in \cref{thm:main}\ref{it:test}
determines the entire collection. For a fixed $M/F$, one sum for each
pair $(H,N)$ in \cref{prop:detect} suffices. The associated base fields $k$ can be
taken to satisfy $[k:\Q]\le [M:\Q_p]$.
\end{corollary}
\begin{proof}
For $H/N$ use \cref{prop:globalize} over a field with unique completion
$M^H$ above $p$. Its degree is $[M^H:\Q_p]$. The analogue of
\eqref{eq:single} and injectivity recover $a_{M^N/M^H}$, and
\cref{prop:detect} gives uniqueness. No torsion or ramification assumption
on the collection enters the argument.
\end{proof}

\subsection{Application to leading terms}\label{sec:application}
The vanishing input that suffices for the local conjecture can also be
expressed without a choice of local representatives.

\begin{corollary}\label{cor:leading}
Fix $p$. Suppose that for every $L/k$ in \cref{thm:main}\ref{it:test},
with $G=\Gal(L/k)$, one has
\begin{equation}\label{eq:input}
       \psi_G^* T\Omega(L/k,0)=T\Omega(L/k,1)
       \quad\text{in }K_0(\Z[G],\R[G])
\end{equation}
with the duality involution $\psi_G^*$ of \cite[\S2.1.4]{BB07}.
Then $R_{M/F}=0$ for all
finite Galois extensions of $p$-adic fields. In particular, simultaneous
vanishing of the two leading term classes for all finite Galois extensions
of number fields implies the local conjecture at every prime.
\end{corollary}
\begin{proof}
By \cite[Theorem~5.2 and Remark~5.4]{BB07}, the difference of the two
sides of \eqref{eq:input} is $\globalclass{L}{k}$. This class is rational
and has the components in \eqref{eq:sum}, as in
\cite[(9.1)--(9.2)]{JNS}. Its vanishing gives \ref{it:test}.
Apply \cref{thm:main}.
\end{proof}

The equivalence in \cref{thm:main} does not use \eqref{eq:input}.
The functional equation identifies the difference. Its vanishing is
the additional arithmetic input in \cref{cor:leading}.

\begin{corollary}[Local epsilon constants at all primes]\label{cor:all}
For every prime $p$, every finite extension $F/\Q_p$ and every
finite Galois extension $M/F$, one has $R_{M/F}=0$.
\end{corollary}
\begin{proof}
The comparison in \cite[Theorem~1.1 and Corollary~5.1]{HJ}
gives $\globalclass{L}{k}=0$ for all finite Galois extensions $L/k$
of number fields. In particular, its $p$-component vanishes for
the totally real extensions in \cref{thm:main}\ref{it:test}.
The implication \ref{it:test}$\Rightarrow$\ref{it:local} of that
theorem proves the claim.
\end{proof}

Only this last application invokes the global vanishing theorem of
\cite{HJ}. That theorem uses the signed Artin orientation
\cite[Theorems~1.1--1.2]{ATCA} and the result on Leopoldt's conjecture
cited there. Its proof does not use the local converse proved here.

\section{Globalizing the representations together}\label{sec:globalize}

We first choose the ground field. The rest of the construction works
over any totally real field with a marked place over $p$.

\begin{lemma}\label{lem:field}
For every finite $F/\Q_p$ there is a totally real number field $k$ with
$k\otimes_{\Q}\Q_p\simeq F$.
\end{lemma}
\begin{proof}
Let $h$ be the minimal polynomial of a primitive element of $F/\Q_p$,
and let $n=\deg h$. Monic polynomials sufficiently close to $h$ over
$\Q_p$ are irreducible and generate $F$ by Krasner's lemma
\cite[Proposition~7.61]{ANT}. At the real place take a neighborhood of
$\prod_{j=1}^n(X-j)$ in which all roots remain real and distinct.
Weak approximation on the $n$ coefficients gives a monic $g\in\Q[X]$
satisfying both requirements. Irreducibility over $\Q_p$ implies
irreducibility over $\Q$, and $k=\Q[X]/(g)$ has the required properties.
\end{proof}

\subsection{Characters and the exceptional case}

Write $\Gamma_K$ for the absolute Galois group of a field $K$. All
representations below are continuous with finite image, over $\Qb$.
We use the character form of the Grunwald--Wang theorem, identifying
finite groups of roots of unity with their complex counterparts.

\begin{lemma}\label{lem:wang}
Let $k$ be totally real, $v\mid p$, and let $\lambda$ be a one-dimensional
character of $\Gamma_{k_v}$ of order $n$. There is a character $\widetilde\lambda$
of $\Gamma_k$ restricting to $\lambda$, trivial at every real place,
of order $n$ or $2n$. One can take order $n$ if $p$ is odd or if
$8\nmid n$.
\end{lemma}
\begin{proof}
Prescribe $\lambda$ at $v$ and the trivial character at every real
place, and let $S$ consist of these places. By
\cite[Definition~A.1 and Proposition~A.3]{Conrad} the order can be
taken to be $n$ unless the special case holds and a product of local
values is nontrivial. In that event order $2n$ suffices. The special
case requires $8\mid n$ and $S_k\subseteq S$ for a certain set $S_k$
of dyadic places. The product is over $S_k$. If $p$ is odd, this
inclusion forces $S_k=\varnothing$, in which case the product is one.
\end{proof}

In particular a degree-$p$ cyclic step always globalizes with the same
degree. At the end of a tower a character of $p$-power order still
globalizes with $p$-power order. A character of order prime to $p$ can
always be kept at its original order. These three statements have
different uses below.

\subsection{An application over the rational field}

Before treating nonabelian groups, we give a direct application of
the character construction to an established global vanishing theorem.

\begin{corollary}\label{cor:abelian}
For every prime $p$, if $M/\Q_p$ is finite abelian, then $R_{M/F}=0$
for every intermediate field $F$.
\end{corollary}
\begin{proof}
Decompose $\Gal(M/\Q_p)$ into cyclic factors. Regard the projections
from $\Gamma_{\Q_p}$ as finite characters and extend each of them over
$\Q$ by \cref{lem:wang}. The field $L$ cut out by their joint kernel
is abelian over $\Q$. At the chosen place above $p$ the local kernel
is exactly $\Gamma_M$, even if a character has doubled in order.
Put $G=\Gal(L/\Q)$ and $A=\Gal(M/\Q_p)\le G$.
By \cite[Corollary~1.3]{BB10} both leading term classes for $L/\Q$
vanish. Hence \cite[Theorem~5.2]{BB07} and \eqref{eq:sum} give
$\ind_A^G R_{M/\Q_p}=0$.

For a finite abelian group $B$ one has
$\K(B)=\Q_p[B]^\times/\Z_p[B]^\times$. If an element of
$\Q_p[A]^\times$ maps to $\Z_p[G]^\times$, both it and its inverse
have integral coefficients in the group basis. Thus induction is
injective here and $R_{M/\Q_p}=0$. Restriction to $\Gal(M/F)$ gives
the assertion by \cref{prop:restriction}.
\end{proof}

For odd $p$ the assertion over $\Q_p$ is due to Breuning
\cite[\S3.2]{BD}. The point of the argument at two is that an
enlargement of an abelian group causes no loss under induction.
For the relation with local epsilon isomorphisms see
\cite[Proposition~7.1.4]{BC17} and the rank-one results of
\cite[Theorem~2.13]{Ven} and \cite[Theorem~3.11]{Nak}.
The proof here uses only the global abelian case and the sum formula
for the assertion over $\Q_p$. For nonabelian groups we will arrange the hypothesis of \cref{thm:inject}.

\subsection{A single irreducible representation}

Fix an embedding at $v$ and write $D=\Gamma_F\subset\Gamma_k$ for the
corresponding decomposition group, where $F=k_v$. Let
$x:D\twoheadrightarrow P$ be a finite $p$-group quotient.
We keep this embedding of $D$ fixed even when the inducing field varies.
This will let us intersect the kernels of the resulting representations
on the same local group.

\Needspace{6\baselineskip}
\begin{lemma}\label{lem:one}
For every absolutely irreducible representation $\rho$ of $P$ there is
a representation $\sigma_\rho$ of $\Gamma_k$ with finite $p$-group
image such that
\[
          \Res_D^{\Gamma_k}\sigma_\rho\simeq \rho\circ x .
\]
It can be chosen trivial on all real decomposition groups.
\end{lemma}
\begin{proof}
By monomiality of finite $p$-groups, in the form of
\cite[Lemma~7.5]{ATCA}, write $\rho=\Ind_U^P\lambda$ with $\lambda$
a linear character of $U$. Choose a chain
\[
          P=P_0>P_1>\cdots>P_j=U,\qquad
          P_{a+1}\lhd P_a,\qquad [P_a:P_{a+1}]=p .
\]
Such a chain is obtained by passing to a maximal subgroup containing
$U$ at each stage. Maximal subgroups of finite $p$-groups are normal of
index $p$, by the normalizer condition. Put $D_a=x^{-1}(P_a)$.

\paragraph{The fields.}
Starting from $H_0=\Gamma_k$, construct a chain of open subgroups such
that for every $a$
\begin{equation}\label{eq:tower}
       H_a=\Gamma_{k_a},\qquad
       D\cap H_a=D_a,\qquad
       \Gamma_k=D H_a,
\end{equation}
where $k_a$ is totally real. In particular $D_a$ is the decomposition
group at the marked place of $k_a$, and that place is the unique one
above $v$ by the double coset description of places.
Given $H_a$ with $a<j$, choose a faithful character of
$P_a/P_{a+1}$ and pull it back to $D_a$.
By \cref{lem:wang} it extends to a character of $H_a$ of order $p$,
trivial at all real places of $k_a$. Let $H_{a+1}$ be its kernel.
The new field $k_{a+1}$ is totally real. The kernel on $D_a$ is
$D_{a+1}$, and surjectivity of the local character onto the global
image gives $H_a=D_aH_{a+1}$. This proves \eqref{eq:tower} by induction.

\paragraph{The character and induction.}
Apply \cref{lem:wang} to $\lambda\circ x|_{D_j}$ over $k_j$, obtaining
a character $\widetilde\lambda$ of $H_j$ of $p$-power order. Set
\[
                      \sigma_\rho=\Ind_{H_j}^{\Gamma_k}\widetilde\lambda.
\]
The single double coset in \eqref{eq:tower} gives
\[
   \Res_D^{\Gamma_k}\sigma_\rho
     \simeq\Ind_{D_j}^{D}(\lambda\circ x|_{D_j})
     \simeq(\Ind_U^P\lambda)\circ x .
\]
The last isomorphism identifies the cosets by $x$.
Complex conjugation at a real place of $k$ fixes every coset of $H_j$
because $k_j$ is totally real. On each summand it acts through a real
decomposition group of $k_j$, on which $\widetilde\lambda$ is trivial.

To check the image, induce one step at a time. If $B\lhd A$ has index
$p$ and a representation of $B$ has finite $p$-group image, its
induction restricted to $B$ is a sum of $p$ conjugate representations.
The image of $B$ embeds in a product of $p$ finite $p$-groups and the
quotient of the full image by this subgroup has order dividing $p$.
Transitivity of induction proves the claim. The same argument includes
$j=0$, when we just use the character from \cref{lem:wang}.
\end{proof}

\subsection{The common extension}

\begin{proof}[Proof of \cref{prop:globalize}]
Write the given quotient as
$(x,y):D\twoheadrightarrow P\times C$ with kernel $\Gamma_M$.
Make the construction of \cref{lem:one} for every $\rho\in\Irr(P)$,
always with the same $D$ and $x$. Let
\[
          s=(\sigma_\rho)_\rho,\qquad W=s(\Gamma_k).
\]
This is a finite $p$-group. On $D$ one has
\[
      \ker(s|_D)=\bigcap_{\rho\in\Irr(P)}\ker(\rho\circ x)=\ker x,
\]
since the regular representation is faithful. Thus $s|_D=i\circ x$
for an injection $i:P\hookrightarrow W$. The coordinate representation
of $W$ at $\rho$ restricts along $i$ to a representation isomorphic to
$\rho$. No compatibility between the choices of extensions of distinct
characters is needed.

Identify $C$ with the roots of unity of order dividing $|C|$.
By \cref{lem:wang}, $y$ extends to $\widetilde y:\Gamma_k\to C$ trivial
at the real places. The image of $(s,\widetilde y)$ is all of $W\times C$.
Indeed it projects onto both factors, and their orders are coprime.
Let $L$ be the fixed field of its kernel. This field is totally real,
and the restriction to $D$ is $(i\times\id_C)\circ(x,y)$. Its kernel
is exactly $\Gamma_M$, proving the assertion about the completion.

In particular we never have to impose disjointness on the fields used
for different $\rho$. Even when a top character doubles in order, the
local kernel is unchanged.
\end{proof}

The proof gives an explicit bound on the size of the global group.
In fact, let $\mathcal S$ contain one character in each
$\Gamma_{\Q_p}$-orbit on $\Irr(P)$. We may use just the coordinates
in $\mathcal S$ to define $s$. Conjugate representations have the
same kernel, and applying a coefficient automorphism to an extension
extends the conjugate character. For each $\rho\in\mathcal S$ fix the
inducing data $(U_\rho,\lambda_\rho)$ above,
put $d_\rho=\dim\rho$ and let $n_\rho$ be the order of $\lambda_\rho$.
Write $b_2=2$ and $b_p=1$ for odd $p$. Then
\begin{equation}\label{eq:degree}
    [L:k]\le |C|\prod_{\rho\in\mathcal S}
       (b_p n_\rho)^{d_\rho}\,p^{(d_\rho-1)/(p-1)} .
\end{equation}
Indeed one induction step replaces an upper bound $u$ for the order
of the image by $p u^p$. Starting at $b_p n_\rho$ and iterating $j$
times with $p^j=d_\rho$ gives the indicated factor. The product bounds
the order of the joint image.

\section{Injectivity of induction on relative groups}\label{sec:inject}

We now prove \cref{thm:inject}. First we recall the determinant
coordinates on relative groups. We then isolate the part of an integral
determinant on which the group logarithm has no kernel.

\subsection{Coordinates and the two directions of functoriality}

For a finite group $G$, let $\mathcal D_A(G)$ be the group of determinant
functions of invertible matrices over $A[G]$, for $A\subseteq\Qb$ a
coefficient ring. On an actual representation $V$, evaluate the matrix
on $V$ and take the determinant of the resulting block matrix. This rule
takes direct sums to products and extends to $\Rep(G)$.
We denote the determinant function of a single unit $u$ by $\Det(u)$.

We use the presentation
\begin{equation}\label{eq:detpres}
 \K(G)=
 \Hom_{\Gamma_{\Q_p}}\bigl(\Rep(G),\Qb^\times\bigr)
                   \big/\mathcal D_{\Z_p}(G).
\end{equation}
Indeed, Swan's injectivity and the relative exact sequence identify
$\K(G)$ with the cokernel of $K_1(\Z_p[G])\to K_1(\Q_p[G])$
\cite[\S3.4, (3.3)--(3.5)]{JN}. The reduced norm identifies the latter
group with the central units of $\Q_p[G]$ \cite[\S2.1.1]{BB07}.
After splitting these are the equivariant tuples on $\Irr(G)$, and
the image from the integral ring consists of integral determinants.
By \cite[(3.5)]{JN}, the torsion subgroup corresponds exactly to tuples
of valuation zero in every coordinate. All these descriptions use
absolute characters, even for nontrivial Schur indices.

For $i:H\hookrightarrow G$ and a table $f$ on $H$, put
$i_*f=f\circ i^*$. For a table $a$ on $G$ and a quotient $G/N$,
the three maps in these coordinates are
\begin{equation}\label{eq:operations}
\begin{aligned}
  (\ind_H^G f)(V)&=f(\Res_H^G V),\\
  (\res_H^G a)(U)&=a(\Ind_H^G U),\\
  (\quot^G_{G/N} a)(V_0)&=a(\operatorname{Inf}_{G/N}^G V_0).
\end{aligned}
\end{equation}
Thus $\ind_H^G f=i_*f$. The formulas follow by evaluation of a matrix
after extension or restriction of scalars
\cite[\S6, (21), (23), (25)]{BW}. For instance, restricting scalars
on a free $G$-module and testing with the right module $U^\vee$ uses
$U^\vee\otimes_{\Qb[H]}\Qb[G]\simeq(\Ind_H^G U)^\vee$.
These formulas apply to split representatives as well.

\subsection{The kernel of abelianization}

Let $E/\Q_p$ be finite unramified, let $\OO$ be its ring of integers,
and write $\varphi$ for the lift of $x\mapsto x^p$ on the residue
field. For a finite $p$-group $B$ let $\OO[\Cl(B)]$ be the free
$\OO$-module on the conjugacy classes of $B$, and let
$\pi_B:\OO[B]\to\OO[\Cl(B)]$ send $g$ to $[g]$. Define
\begin{align*}
 J_B&=\ker\bigl(\OO[B]\longrightarrow\OO[B^{\ab}]\bigr),\\
 \mathcal L_B&=\ker\bigl(\OO[\Cl(B)]\longrightarrow\OO[B^{\ab}]\bigr)
              =\pi_B(J_B),\\
 \mathcal U_B&=\Det(1+J_B).
\end{align*}
Every element of $1+J_B$ is a unit. In fact the augmentation ideal
modulo $p$ is nilpotent for a finite $p$-group. This follows by induction
on $|B|$, passing to the quotient by a central element $z$ of order $p$
and using $(z-1)^p=0$ in the residue group algebra. Completeness then
gives the unit criterion by reduction.

We use the integral group logarithm in the form proved by
Chinburg, Pappas and Taylor \cite[Theorems 1.2(a), 1.4(a), 3.16 and (3.9)]{CPT}.
There are an exact sequence and an isomorphism of abelian groups
\begin{equation}\label{eq:cpt}
\begin{gathered}
  1\longrightarrow \mathcal U_B\longrightarrow\mathcal D_\OO(B)
     \longrightarrow \OO[B^{\ab}]^\times\longrightarrow 1,\\
  \ell_B:\mathcal U_B\xrightarrow{\ \sim\ }\mathcal L_B,\qquad
  \ell_B(\Det u)=(1-p^{-1}\Psi)\pi_B(\log u),
       \qquad \Psi(c[g])=\varphi(c)[g^p].
\end{gathered}
\end{equation}
The right-hand map in the sequence is restriction of the determinant to
the linear characters, viewed as evaluation of the ordinary determinant
over the abelian group ring. The ring $\OO$ is a torsion-free
$p$-adically complete domain with the displayed Frobenius lift.
In the notation of \cite[(3.2)]{CPT}, $\ell_B$ is $\nu/p$ restricted
to the abelianization kernel. The series for $\log u$ converges in $E[B]$ by the nilpotence
just used. We extend $\pi_B$ and $\Psi$ to coefficients in $E$ before
applying the integrality assertion of \eqref{eq:cpt}. All these maps are natural in $B$ since the ring maps
preserve powers, commute with $\varphi$ on coefficients and send a class
representative to a representative of its image class.

\begin{lemma}\label{lem:saturation}
Under the hypothesis of \cref{thm:inject}, $P^{\ab}\to W^{\ab}$ is
injective and $i_*:\mathcal L_P\to\mathcal L_W$ is injective with
torsion-free cokernel.
\end{lemma}
\begin{proof}
Every linear character of $P$ lifts to a virtual character of $W$.
Taking its virtual determinant, the ratio of the determinants of its
positive and negative parts, yields a linear character of $W$ extending
the given character. This proves the assertion for the abelianizations.

If two elements of $P$ become conjugate in $W$, all restricted characters
agree on them. Surjectivity and separation by irreducible characters make
them conjugate in $P$. Thus the map $[g]\mapsto[i(g)]$ embeds the basis
of $\OO[\Cl(P)]$ into that of $\OO[\Cl(W)]$.
Suppose $z\in\mathcal L_W$ and $mz=i_*b$ with $m>0$ an integer and
$b\in\mathcal L_P$. Coefficients outside the image of this basis must
vanish, so $z=i_*a$ for $a\in\OO[\Cl(P)]$. Then $ma=b$, and projecting
to the torsion-free module $\OO[P^{\ab}]$ gives $a\in\mathcal L_P$.
\end{proof}

\begin{figure}[ht]
\centering
\begin{tikzcd}[column sep=5.1em,row sep=2.1em]
 \mathcal U_P \arrow[r,"\ell_P","\sim"']\arrow[d,hook,"i_*"']&
 \mathcal L_P\arrow[d,hook,"i_*"]\arrow[r,hook]&
 \OO[\Cl(P)]\arrow[d,hook,"{[g]\mapsto[i(g)]}"]\\
 \mathcal U_W \arrow[r,"\ell_W","\sim"']&
 \mathcal L_W\arrow[r,hook]&\OO[\Cl(W)]
\end{tikzcd}
\caption{The diagram uses the same unramified coefficient ring in both
rows. The right vertical arrow includes a subset of the basis. The middle
arrow has torsion-free cokernel by \cref{lem:saturation}, and the two
logarithm isomorphisms transfer this property to the left arrow.}
\label{fig:saturation}
\end{figure}

This argument concerns $\mathcal U_B$. For all integral determinants the
analogous assertion about the cokernel fails even for $C_p\subset C_{p^2}$.
A generator of $C_{p^2}$ has order $p$ modulo the units of the smaller
group ring, although every linear character of $C_p$ extends.

\subsection{From integral powers to an integral determinant}

\begin{lemma}\label{lem:pullback}
Assume $i$ satisfies the hypothesis of \cref{thm:inject}. Let
$f:\Rep(P)\to\Qb^\times$ be multiplicative on sums and equivariant over
$E$. Suppose $f^m\in\mathcal D_\OO(P)$ for some positive integer $m$
and $i_*f\in\mathcal D_\OO(W)$. Then $f\in\mathcal D_\OO(P)$.
\end{lemma}
\begin{proof}
The values of $f$ on the linear characters are the evaluations of a
unique $a\in E[P^{\ab}]^\times$, by Fourier inversion and equivariance.
Write $j:P^{\ab}\hookrightarrow W^{\ab}$ for the map of
\cref{lem:saturation}. The evaluations of $j(a)$ on all linear characters
of $W$ are those of $i_*f$. By \eqref{eq:cpt} this gives
$j(a)\in\OO[W^{\ab}]^\times$. Comparing coefficients in the group basis,
first for $j(a)$ and then for $j(a)^{-1}$, gives
$a\in\OO[P^{\ab}]^\times$.

Lift $a$ to $d\in\mathcal D_\OO(P)$ by \eqref{eq:cpt} and replace $f$
by $f/d$. Both hypotheses persist, and now $f$ is one on all linear
characters. Thus $f^m\in\mathcal U_P$ and $i_*f\in\mathcal U_W$.
By naturality in \cref{fig:saturation},
\begin{equation}\label{eq:mpower}
    m\,\ell_W(i_*f)=i_*\ell_P(f^m).
\end{equation}
By \cref{lem:saturation}, $\ell_W(i_*f)$ belongs to
$i_*\mathcal L_P$. Hence $i_*f=i_*d_0$ for some $d_0\in\mathcal U_P$,
using both surjectivity of $\ell_P$ and injectivity of $\ell_W$.
Finally $i^*:\Rep(W)\to\Rep(P)$ is onto, so $f=d_0$.
\end{proof}

In \eqref{eq:mpower} the logarithm was taken only of integral
determinants in the indicated kernels. In particular no logarithm of
the unknown table $f$ was used.

\begin{proof}[Proof of \cref{thm:inject}]
Represent a class in the kernel by a table $f$ as in \eqref{eq:detpres}
for $P\times C$. Its pushforward is an integral determinant.
The restriction on virtual characters for the two products is surjective
by tensoring with each irreducible character of $C$. Every value of
the pushforward has valuation zero, since an integral matrix and its
inverse preserve a direct sum of stable lattices. Surjectivity gives
the same assertion for every value of $f$. By
\eqref{eq:detpres} and the torsion description following it, there is
an integer $m>0$ such that $f^m\in\mathcal D_{\Z_p}(P\times C)$.

Choose one $\tau$ in each Frobenius orbit on $\Irr(C)$.
Put $E_\tau=\Q_p(\tau(C))$ and $\OO_\tau=\Z_p[\tau(C)]$.
Since $p\nmid|C|$, these are unramified fields and their rings of integers.
Evaluation gives
\begin{equation}\label{eq:cyclic}
      \Z_p[C]\simeq\prod_{\tau}\OO_\tau .
\end{equation}
Indeed $X^{|C|}-1$ has separable reduction, and Hensel lifting its
irreducible factors gives exactly these orbits. For each representative
let $f_\tau(V)=f(V\otimes\tau)$ on $P$. This table is equivariant over
$E_\tau$. Evaluating the matrices for $f^m$ and $(i\times\id_C)_*f$
at $\tau$ shows that $f_\tau^m$ and $i_*f_\tau$ are integral determinants
over $\OO_\tau$. By \cref{lem:pullback} so is $f_\tau$.

Choose realizing matrices of the same size by adjoining identity blocks.
Combine them by \eqref{eq:cyclic} over $\Z_p[P\times C]$. Their
determinant agrees with $f$ on the chosen components and hence on every
component by Galois equivariance. This proves the injectivity.
\end{proof}

\begin{example}\label{ex:q8}
For the quaternion group $Q_8$ at two, take the table which is one on
the four linear characters and $-1$ on the unique irreducible character
$\rho$ of degree two. This equivariant table has zero logarithm in
every coordinate. Its class is nonzero, since an integral determinant
with these values would have order two in the torsion-free group
$\mathcal U_{Q_8}$. Even the identities
\[
       f(V\otimes V')=f(V)^{\dim V'} f(V')^{\dim V}
\]
hold. Tensoring $\rho$ by a line preserves $\rho$, and
$\rho\otimes\rho$ is the sum of the four lines.
This table and the one in \cref{ex:fusion} illustrate the algebra of
relative classes. Neither construction uses a local field extension.
\end{example}

\section{Detection by sections of a finite group}\label{sec:descent}

We prove \cref{prop:detect}. It is a useful consequence of the following
determinant criterion. We state the part we use, including the allowance
on coefficients.

\begin{theorem}[{\cite[Theorem~7.7]{ATCA}}]\label{thm:external}
Let $G$ be finite and let $f:\Rep(G)\to\Qb^\times$ be a
$\Gamma_{\Q_p}$-equivariant homomorphism. Write $f_H=f\circ\Ind_H^G$.
Suppose that both of the following hold, allowing a finite unramified
extension of $\Q_p$ with ring of integers $\OO$ in each test.
\begin{enumerate}
\item For each $H\le G$ there is an $a_H\in\OO[H^{\ab}]^\times$ with
$f_H(\eta)=\eta(a_H)$ for every linear character $\eta$ of $H$.
\item For each direct $p$-elementary $H\le G$ the whole table $f_H$
belongs to $\mathcal D_\OO(H)$.
\end{enumerate}
Then $f$ is the determinant of a unit of $\Z_p[G]$.
\end{theorem}

The criterion belongs to finite group ring theory. Its proof in
\cite[\S7.6]{ATCA} uses two forms of Brauer induction and the fixed
point theorem \cite[Theorem~1.5]{CPT}. It is independent of the
results on special values in that preprint. The first test is
simultaneous on all lines of a subgroup. To obtain it we use quotients
as well as restrictions.

\begin{proof}[Proof of \cref{prop:detect}]
Let $f$ represent a class in the kernel. For a direct $p$-elementary
subgroup $H$ take $N=1$. By \eqref{eq:operations} we have
$f_H\in\mathcal D_{\Z_p}(H)$, giving the second test.

Now fix an arbitrary $H$ and write $H^{\ab}=B\times A$ with $B$ its
$p$-part and $A$ of order prime to $p$. Choose a finite unramified
extension $E/\Q_p$ containing all $|A|$-th roots of unity and let
$\OO$ be its integer ring. For each $\tau\in\Irr(A)$, use the
quotient of $H$ given by
\[
                H\longrightarrow B\times (A/\ker\tau).
\]
This is a direct $p$-elementary section. The image of the restricted
class vanishes there, so the table on its characters comes from a
single unit of $\Z_p[B\times (A/\ker\tau)]$ by commutativity.
Evaluating that unit at $\tau$ gives $b_\tau\in\OO[B]^\times$ with
\[
                  \eta(b_\tau)=f_H(\eta\otimes\tau)
                        \quad(\eta\in\Irr(B)),
\]
where characters on the right are inflated to $H$.
Since $|A|$ is invertible in $\OO$, the elements
\[
 e_\tau=|A|^{-1}\sum_{a\in A}\tau(a)^{-1}a\in\OO[A]
\]
are orthogonal idempotents of sum one. The single unit
$a_H=\sum_\tau b_\tau e_\tau$ has the required values on all linear
characters of $H$. This gives the first test, so \cref{thm:external}
and \eqref{eq:detpres} prove that the original class was zero.
\end{proof}

\section{Restriction of the local class}\label{sec:restriction}

We finish the verification of \eqref{eq:compat}. The implication from
vanishing over a field to vanishing over an intermediate field, as
in \cite[Proposition~20]{BD}, alone would not identify the coordinates
of the map in \cref{prop:detect}. We record the equality with the
normalizations needed here.

\begin{proposition}\label{prop:restriction}
Let $M/F$ be a finite Galois extension of $p$-adic fields with group
$G$. For every subgroup $H\le G$, put $F'=M^H$. Then
\[
                       \res_H^G R_{M/F}=R_{M/F'}.
\]
\end{proposition}

\begin{proof}
Use the conventions of \cite[\S\S3.1--3.2]{BD} and
\cite[pp.~1--2]{Ni}. In the relative group with second ring
$\Qb[G]$, the class is
\begin{equation}\label{eq:four}
             R_{M/F}=T_{M/F}+C_{M/F}+U_{M/F}
                          -\widehat\partial_G(m_{M/F}).
\end{equation}
Here $\widehat\partial_G$ is the boundary after identifying the
split $K_1$ with the units of the center by determinants. The total
class lies in $\K(G)_{\rm tors}$ by \cite[Theorem~5.1(iii)]{JN}.
The map from $\K(H)$ to the split relative group is injective by
\eqref{eq:detpres}, since the same integral determinants occur in
the two presentations. Thus it suffices to compare the four terms
over $\Qb$.

\paragraph{Gauss sums.}
At a character $\chi$ of $G$ the representative for $T_{M/F}$ is the
Galois Gauss sum over $\Q_p$ of $\Ind_{\Gamma_F}^{\Gamma_{\Q_p}}\chi$,
with inflation understood and a fixed embedding for the algebraic
values. By \eqref{eq:operations} the coordinate at an $H$-character
$\eta$ after restriction is obtained by using $\Ind_H^G\eta$.
Induction in stages gives precisely
$\Ind_{\Gamma_{F'}}^{\Gamma_{\Q_p}}\eta$. Thus the two Gauss sum
terms agree.

\paragraph{The cohomological term.}
Choose a full projective $\Z_p[G]$-lattice $\mathcal A$ in the integers
of $M$ deep enough for the exponential to be an isomorphism onto its
image $X$. One may scale a normal basis lattice by a sufficiently high
power of $p$. Then $X$ is open of finite index in $\OO_M^\times$
and is cohomologically trivial since it is isomorphic to $\mathcal A$.
The lattice stays projective on restriction, since
$\Z_p[G]$ is free over $\Z_p[H]$. Use this same $\mathcal A$ on both
sides. The formula is
\[
   C_{M/F}=E_G(X)_p-[\mathcal A,\rho_M,\mathcal H_M],\qquad
   \mathcal H_M=\bigoplus_{\sigma:M\hookrightarrow\Qb}\Z_p,\qquad
   \rho_M(a\otimes t)=(\sigma(a)t)_\sigma .
\]
The embeddings are all $\Q_p$-embeddings, so restriction gives the
second triple for $F'$ without any change of indexing.

For $E_G(X)$ one uses the two middle terms in degrees zero and one
of a two-extension
\[
      0\longrightarrow M^\times/X\longrightarrow A^0
       \longrightarrow A^1\longrightarrow\Z\longrightarrow 0
\]
representing the image of the local fundamental class.
The rational identification from degree zero to degree one is the
normalized valuation $v_M$. In the older Euler characteristic
convention the map from odd to even cohomology is $v_M^{-1}$,
as in \cite[\S2.2, (1)]{BC16}. We use the projective resolution convention
of \cite[\S3.1]{BD} on both sides. The change of extension convention
discussed in \cite[Remark~5.4]{BB07} would negate both fundamental
classes in the comparison below.

Restriction of the fundamental class is the fundamental class for
$M/F'$ \cite[III, Lemma~2.7, (31)]{CFT}. Indeed restriction multiplies
the local invariant by $[F':F]$, taking $1/|G|$ to $1/|H|$.
Projection to $M^\times/X$ commutes with this operation.
Consequently the restricted extension and the one for $H$ represent
the same Yoneda class. They are connected by a chain of extension maps
that are the identity on the two ends. On the middle complexes these
maps are quasi-isomorphisms preserving the identified cohomology.
The valuation is still $v_M$ in both cases. A bounded projective
replacement for the perfect complex and the rational splittings used to
compute the refined Euler characteristic restrict to such choices for
$H$. Its defining triple therefore restricts to the triple for the same
trivialized complex over $H$. Passing to the $p$-component gives the
required equality of the $E$-terms.

\paragraph{The unramified term.}
We use the characterization of Breuning's $U_{M/F}$ recalled in
\cite[p.~358, (56) and the preceding paragraph]{BC17}. It becomes
zero upon extension of the integral coefficients to the integers of
the maximal tame extension of $\Q_p$. A split representative $u$ satisfies
\[
 \frac{\omega\bigl(u(\omega^{-1}\chi)\bigr)}{u(\chi)}
     =\det\bigl(\Ind_{\Gamma_F}^{\Gamma_{\Q_p}}\chi\bigr)(\omega^{\nr})
         \qquad(\omega\in\Gamma_{\Q_p}).
\]
Here $\omega^{\nr}$ is the component in the abelianized group acting
as $\omega$ on the maximal unramified extension and trivially on the
$p$-power roots of unity. Determinants of induced representations
factor through the abelianization. The two conditions determine the
class uniquely. Restriction commutes with the tame scalar extension.
For the second condition take $u_H(\eta)=u(\Ind_H^G\eta)$ and use
commutation of character induction with $\omega$ and induction in
stages as for the Gauss sums. Both conditions hold over $F'$, which
proves the assertion for $U$.

\paragraph{The Euler correction.}
Let $I$ be inertia, $\Phi$ a lift of arithmetic Frobenius, $q$ the
cardinality of the residue field of $F$, and $f=|G/I|$.
On a representation $V$ the multiplicative evaluation of the central
element in \cite[(11)]{BD} is
\begin{equation}\label{eq:euler}
     m_{M/F}(V)=
      f^{\dim V^G}
       \frac{\det(1-q^{-1}\Phi\mid V^I)}
            {\det{}'(1-\Phi^{-1}\mid V^I)} .
\end{equation}
The prime means the product of the nonzero eigenvalues. To check the
formula it suffices to consider an irreducible $V$. Either $V^I=0$ or
$V$ factors through the cyclic quotient $G/I$ and is one-dimensional.
Replacing zero factors by one in the latter case gives exactly
\eqref{eq:euler}.

Let $V=\Ind_H^G U$ and set $d=[G:HI]$, $I'=H\cap I$.
The residue cardinality and relative residue degree for $M/F'$ are
$q^d$ and $f/d$. Let $\Phi'\in H$ have image $\Phi^d I$ in $G/I$.
Taking $I$-invariants in the induced representation gives
\[
  V^I\simeq \Ind_{HI/I}^{G/I} U^{I'},
                   \qquad HI/I\simeq H/I'.
\]
Indeed the $I$-orbits on $G/H$ correspond to $G/HI$, and over the
identity orbit the invariants are determined by the value in $U^{I'}$.
Thus $\Phi$ cycles $d$ copies of $U^{I'}$ with return map $\Phi'$.
For either sign,
\begin{equation}\label{eq:cycle}
 \det(1-z\Phi^{\pm1}\mid V^I)
       =\det(1-z^d(\Phi')^{\pm1}\mid U^{I'}).
\end{equation}
For example, each eigenline of the return map of eigenvalue $c$
contributes $1-cz^d$ on the corresponding cycle.

Set $z=q^{-1}$ for the numerator. For the denominator put
$r=\dim U^H=\dim V^G$, divide the negative-sign identity in
\eqref{eq:cycle} by $(1-z)^r$, and take $z=1$. All Frobenius actions
here have finite order. Since $(1-z^d)/(1-z)$ takes the value $d$,
we obtain
\[
 \det{}'(1-\Phi^{-1}\mid V^I)
      =d^r\det{}'(1-(\Phi')^{-1}\mid U^{I'}).
\]
The prefactor in \eqref{eq:euler} therefore changes from $f^r$ to
$(f/d)^r$, as required. We have proved
$m_{M/F}(\Ind_H^G U)=m_{M/F'}(U)$. This proves the last compatibility
by \eqref{eq:operations} and completes the proof.
\end{proof}

Combining \cref{prop:restriction} with the quotient formula in
\cite[Theorem~5.1(i)]{JN} proves \eqref{eq:compat}, and hence
completes the proof of \cref{thm:main}.

\section{Concluding remarks}\label{sec:end}

For a fixed local extension, \cref{cor:recover} and \eqref{eq:degree}
bound the number of global classes needed and the degrees of the
extensions used to recover it. The bound uses a product over
Galois orbits of irreducible representations. The proof of \cref{thm:inject}
uses only surjectivity on virtual characters. It would be useful to
determine how small a global image can be obtained under that weaker
requirement, especially when the local group has many linear characters.

The reduction concerns the finite group rings and the class in
\eqref{eq:four}. It makes no assertion about epsilon isomorphisms for
general $p$-adic representations or about passage to infinite towers.

\section*{Use of artificial intelligence}
AI systems were used extensively to develop the arguments, search the
literature, draft the manuscript and review the proofs in separate
contexts. These checks do not constitute independent human peer review
or a formal verification of the paper.

\small
\let\fullbibliography\thebibliography
\renewcommand{\thebibliography}[1]{%
  \fullbibliography{#1}%
  \setlength{\itemsep}{1pt plus .4pt}%
  \setlength{\parsep}{0pt}}
\bibliographystyle{alpha}
\bibliography{refs}

@article{BB03,
  author = {Werner Bley and David Burns},
  title = {Equivariant epsilon constants, discriminants and {\'e}tale cohomology},
  journal = {Proc. London Math. Soc. (3)},
  volume = {87},
  number = {3},
  year = {2003},
  pages = {545--590},
  note = {\journaldoi{10.1112/S0024611503014217}}
}

@article{Br04,
  author = {Manuel Breuning},
  title = {Equivariant local epsilon constants and {\'e}tale cohomology},
  journal = {J. London Math. Soc. (2)},
  volume = {70},
  number = {2},
  year = {2004},
  pages = {289--306},
  note = {\journaldoi{10.1112/S002461070400554X}}
}

@article{BB07,
  author = {Manuel Breuning and David Burns},
  title = {Leading terms of {Artin} {$L$}-functions at {$s=0$} and {$s=1$}},
  journal = {Compos. Math.},
  year = {2007},
  volume = {143},
  number = {6},
  pages = {1427--1464},
  note = {\journaldoi{10.1112/S0010437X07002874}}
}

@article{BD,
  author = {Werner Bley and Ruben Debeerst},
  title = {Algorithmic proof of the epsilon constant conjecture},
  journal = {Math. Comp.},
  volume = {82},
  number = {284},
  pages = {2363--2387},
  year = {2013},
  note = {Numbering as in \paperoff{1107.2745v2}}
}

@article{JN,
  author = {Henri Johnston and Andreas Nickel},
  title = {On the equivariant {Tamagawa} number conjecture for {Tate} motives and unconditional annihilation results},
  journal = {Trans. Amer. Math. Soc.},
  volume = {368},
  number = {9},
  pages = {6539--6574},
  year = {2016},
  note = {Numbering as in \paperoff{1210.8298v5}}
}

@article{JNS,
  author = {Henri Johnston and Andreas Nickel},
  title = {On the {$p$}-adic {Stark} conjecture at {$s=1$} and applications},
  journal = {J. London Math. Soc. (2)},
  volume = {101},
  number = {3},
  year = {2020},
  pages = {1320--1354},
  note = {With an appendix by Tommy Hofmann, Henri Johnston and Andreas Nickel. \paperoff{1703.06803v5}}
}

@article{BC16,
  author = {Werner Bley and Alessandro Cobbe},
  title = {Equivariant epsilon constant conjectures for weakly ramified extensions},
  journal = {Math. Z.},
  volume = {283},
  year = {2016},
  pages = {1217--1244},
  note = {\paperoff{1406.3168v1}}
}

@article{BC17,
  author = {Werner Bley and Alessandro Cobbe},
  title = {The equivariant local {$\varepsilon$}-constant conjecture for unramified twists of {$\mathbb{Z}_p(1)$}},
  journal = {Acta Arith.},
  volume = {178},
  number = {4},
  year = {2017},
  pages = {313--383},
  note = {\journaldoi{10.4064/aa8567-10-2016}}
}

@article{BW,
  author = {Werner Bley and Stephen M. J. Wilson},
  title = {Computations in relative algebraic {$K$}-groups},
  journal = {LMS J. Comput. Math.},
  volume = {12},
  year = {2009},
  pages = {166--194},
  note = {\journaldoi{10.1112/S1461157000001480}}
}

@article{CPT,
  author = {Ted Chinburg and Georgios Pappas and Martin J. Taylor},
  title = {{$K_1$} of a {$p$}-adic group ring {I}. {The} determinantal image},
  journal = {J. Algebra},
  volume = {326},
  year = {2011},
  pages = {74--112},
  note = {Numbering as in \paperoff{0904.2563v1}}
}

@misc{Conrad,
  author = {Brian Conrad},
  title = {Lifting global representations with local properties},
  year = {2011},
  howpublished = {\href{https://math.stanford.edu/~conrad/papers/locchar.pdf}{Manuscript, December 11}},
  note = {Appendix A, pp.~31--32}
}

@article{KP,
  author = {Chandrashekhar Khare and Dipendra Prasad},
  title = {Extending local representations to global representations},
  journal = {J. Math. Kyoto Univ.},
  volume = {36},
  number = {3},
  pages = {471--480},
  year = {1996},
  note = {\href{https://www.math.iitb.ac.in/~dprasad/ext.pdf}{Authors' version}}
}

@article{HW,
  author = {Yonatan Harpaz and Olivier Wittenberg},
  title = {Z{\'e}ro-cycles sur les espaces homog{\`e}nes et probl{\`e}me de {Galois} inverse},
  journal = {J. Amer. Math. Soc.},
  volume = {33},
  number = {3},
  year = {2020},
  pages = {775--805},
  note = {\paperoff{1802.09605v2}}
}

@misc{Ni,
  author = {Andreas Nickel},
  title = {An equivariant {Iwasawa} main conjecture for local fields},
  year = {2019},
  howpublished = {\href{https://www.unibw.de/timor/mitarbeiter/nickel/epsilon.pdf}{Author's version of May 10}}
}

@misc{CFT,
  author = {James S. Milne},
  title = {Class field theory},
  howpublished = {\href{https://www.jmilne.org/math/CourseNotes/CFT.pdf}{Course notes, version 4.03}},
  year = {2020}
}

@misc{ANT,
  author = {James S. Milne},
  title = {Algebraic number theory},
  howpublished = {\href{https://www.jmilne.org/math/CourseNotes/ANT.pdf}{Course notes, version 3.08}},
  year = {2020}
}

@misc{ATCA,
  author = {{OpenAI}},
  title = {Signed special values of {Artin} {$L$}-functions},
  howpublished = {The arithmetic tensor curve, \atcpart{XV.A}},
  year = {2026},
  note = {Preprint dated December 30, revision \texttt{a2bbc6fd79ca}}
}

@misc{ATCB,
  author = {{OpenAI}},
  title = {Periods and signed leading terms of algebraic {Hecke} {$L$}-functions},
  howpublished = {The arithmetic tensor curve, \atcpart{XV.B}},
  year = {2026},
  note = {Preprint dated December 30, revision \texttt{a2bbc6fd79ca}}
}

@misc{ATCT,
  author = {{OpenAI}},
  title = {{Hecke} actions on {Shimura} towers and their integral cohomology},
  howpublished = {The arithmetic tensor curve, \atcpart{XXVIII}},
  year = {2026},
  note = {Preprint dated December 30, revision \texttt{a2bbc6fd79ca}}
}

@article{BB10,
  author = {Manuel Breuning and David Burns},
  title = {On equivariant {Dedekind} zeta-functions at {$s=1$}},
  journal = {Doc. Math.},
  volume = {Extra Volume Suslin},
  year = {2010},
  pages = {119--146},
  note = {\href{https://ftp.gwdg.de/pub/EMIS/journals/DMJDMV/vol-suslin/breuning_burns.pdf}{Journal text}}
}

@article{Ven,
  author = {Otmar Venjakob},
  title = {On {Kato}'s local {$\varepsilon$}-isomorphism conjecture for rank-one {Iwasawa} modules},
  journal = {Algebra Number Theory},
  volume = {7},
  number = {10},
  pages = {2369--2416},
  year = {2013},
  note = {\href{https://www.mathi.uni-heidelberg.de/~venjakob/papervenjakob/CMEPSrevised.pdf}{Author's version}}
}

@article{Nak,
  author = {Kentaro Nakamura},
  title = {A generalization of {Kato}'s local {$\varepsilon$}-conjecture for {$(\varphi,\Gamma)$}-modules over the {Robba} ring},
  journal = {Algebra Number Theory},
  volume = {11},
  number = {2},
  pages = {319--404},
  year = {2017},
  note = {\journaldoi{10.2140/ant.2017.11.319}}
}

@misc{HJ,
 author = {Kun He and Wenjie Jian},
 title = {Integral comparison of {Artin} leading terms at zero and one},
 year = {2027},
 note = {Companion preprint. \href{https://github.com/yyxxddjj/math-preprints/blob/11f0d0289f1bb1a27cde8d643a80c5962d8c4031/2027-01-artin-leading-terms/artin-leading-terms-en.pdf}{Full text, revision \texttt{11f0d0289f1b}}}
}
\end{document}